\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[left=16mm,right=16mm,top=14mm,bottom=16mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 607: A Short, Lean-Verified Proof by Removing the Largest Line},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}

\newcommand{\N}{\mathbb N}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/607}{#1}}
\title[Erd\H{o}s Problem 607: Removing the Largest Line]{Erd\H{o}s Problem 607:\\ A Short, Lean-Verified Proof by Removing the Largest Line}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}

\makeatletter
\def\@settitle{\global\topskip14pt\relax \begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-5pt}}
\makeatother
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{Mathlib v4.37.1}}
\newcommand{\leanarchive}{\href{https://doi.org/10.5281/zenodo.25678747}{Lean archive on Zenodo}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of \problem{Erd\H{o}s Problem 607} that is significantly simpler and more direct than Szemer\'edi and Trotter's argument for the more general problem allowing repeated sizes. We prove a strict upper bound for every $n\ge1$ and show that its exponential constant is best possible.
\end{abstract}
\maketitle\vspace{-14pt}
\raggedbottom
\setlength{\abovedisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
For a set $X$ of $n$ points in the plane, record the distinct sizes $|X\cap\ell|\ge2$ as $\ell$ runs over lines. Let $F(n)$ count the different sets so obtained. For earlier bounds and formalizations see~\cite{ST,CPR,D,E,P,Fi}.
\begin{mainthm}
Put $B=\pi^2/12$ and $A=B+(\log 2)^2/2$. Then
\[
 F(n)<e^{2\sqrt{An}}\quad(n\ge1),\qquad
 \sup_{n\ge1}\frac{\log F(n)}{\sqrt n}=\lim_{n\to\infty}\frac{\log F(n)}{\sqrt n}=2\sqrt A.
\]
The supremum is never attained. The strict bound also holds for sets of block sizes $\ge2$ on $n$ points when any two blocks meet in at most one point.
\end{mainthm}
\begin{proof}
For $h>0$ write $Z_N(h,a)=\sum_{t=1}^N\log(1+e^{a-t/h})$. Expanding $\log(1+x)=\log(1-x^2)-\log(1-x)$ in positive differences and summing geometric series gives
\[
 Z_N(h,0)\le\sum_{m\ge1}\frac1m\sum_{t\ge1}(e^{-mt/h}-e^{-2mt/h})
 =\sum_{m\ge1}\frac1{m(e^{m/h}-e^{-m/h})}\le h\sum_{m\ge1}\frac1{2m^2}=hB .
\]
Each logarithm is positive, so $Z_N(h,0)<Z_{N+1}(h,0)\le hB$. As $h\to\infty$ through integers, $Z_{h^2}(h,0)/h\to B$ by dominated convergence. After division by $h$ each series term tends to $1/(2m^2)$, and the omitted logarithms sum to at most $e^{-h}/(e^{1/h}-1)$.

\emph{Upper bound.} Choose one line or block of each size $s_1>\cdots>s_r$ and delete their points in order. The $i$th loses at most $i-1$ points, so $\sum_{i\le j}s_i\le n+\binom j2$~\cite{CPR}. Take the last $j$ with $s_j\ge j$, or zero for the empty set. Then $T=\{s_i-j+1:i\le j\}\subseteq[1,n]$ determines $j=|T|$ and the first $j$ sizes. Its sum $s$ is at most $n-\binom j2$. The rest form a subset of $\{2,\ldots,j\}$. With $d=\max(0,j-1)$,
\[
 d\log 2\le d^2/(2h)+h(\log 2)^2/2\le(n-s)/h+h(\log 2)^2/2.
\]
Summing $2^d$ over $T$ gives $\log F(n)\le n/h+h(\log 2)^2/2+Z_n(h,0)<n/h+Ah$. Take $h=\sqrt{n/A}$.

\emph{Matching lower bound.} Group the subsets of $[1,N]$, $N=h^2$, by size $j$ and sum $s$. Choose a class of size $g$ maximizing $g e^{-s/h}$. These weights sum to $e^{Z_N(h,0)}$ over $O(h^6)$ classes. Hence, writing $x=j/h$, $y=s/h^2$, we have $P=(\log g)/h-y\to B$. Comparing this class with the full product at scale $th$ gives
\[
 P+(1-1/t)y\le Z_N(th,0)/h\le tB\qquad(t>0).
\]
Thus $\limsup y\le tB$ for $t>1$ and $\liminf y\ge tB$ for $t<1$, so $y\to B$. Likewise for $a=\pm r/h$, $r\in\N$, $r\le N$,
\[
 P+ax\le Z_N(h,a)/h\le B+a\log 2+a^2.
\]
Indeed, shift the indices by $r$. For $a>0$ add $r$ initial terms and drop the last $r$. For $a<0$ remove the first $r$ terms from $Z_{N+r}(h,0)$. Each initial term differs from $\log 2$ by at most $r/h=|a|$. Take $r=\lfloor\delta h\rfloor$ and let $h\to\infty$, then $\delta\downarrow0$. Thus $x\to\log 2$ and $\log g\sim 2Bh$.

For large $h$ we have $j\ge3$. For each $T$ in the class take $\{j+t:t\in T\}$ and any subset of $\{3,\ldots,j\}$. List these as $d_1>d_2>\cdots$. By Manyama~\cite{OEIS}, adjoining $2$ gives a realizable set whenever
$n\ge\sum_i\max(0,d_i+1-i)=s+j(j+1)/2\sim Ah^2$.
The sizes above $j$ recover $T$. Take $h=\lfloor\sqrt n/b\rfloor$ with $b>\sqrt A$. Eventually $F(n)\ge g\,2^{j-2}$, so $\liminf(\log F(n))/\sqrt n\ge 2A/b$. Let $b\downarrow\sqrt A$. The limit is the supremum by the strict upper bound.
\end{proof}
\noindent\textit{Prior work.} Kotesovec predicted this rate~\cite{OEIS}. Our proof is independent of the sharper asymptotic reported in~\cite{Davis}.\par
\noindent{\footnotesize\textbf{Formal verification.} \leanarchive{}. In Lean~4.37.1 with \mathlibversion, \texttt{erdos\_607\_strict}, \texttt{blocks\_strict}, \texttt{optimal\_rate}, \texttt{optimal\_sup} and \texttt{not\_attained} prove the theorem using Manyama’s \texttt{realizable\_iff}~\cite{Geo} for the lower bound. Lean kernel and Nanoda replay passed with only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{baa1d13183c4587d}.\par}
\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}

\end{document}